\documentclass[11pt,a4paper]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\else
  \usepackage{fontspec}
\fi
\usepackage[french]{babel}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{float}
\usepackage{array}
\usepackage[margin=2.6cm]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{proposition}{Proposition}
\theoremstyle{remark}

\newtheorem*{theoreme}{Théorème}

\newcommand{\f}[3]{(#1,\,#2,\,#3)}

\title{«~Il y aurait plusieurs choses à rectifier~» :\\
une objection de Sophie Germain à la composition des formes\\
de Gauss (BnF, Français 9118, f.~86)}
\author{Michel Hua\thanks{ORCID \href{https://orcid.org/0009-0002-8304-0683}{0009-0002-8304-0683}.}\\\small Chercheur indépendant}
\date{Décembre 2026}

\begin{document}
\maketitle

\begin{abstract}
Un feuillet non daté des papiers de Sophie Germain (BnF, Français 9118,
f.~86) conteste un exemple des \emph{Disquisitiones arithmeticae}. Il
porte sur la composition des formes quadratiques binaires
$ax^2 + 2bxy + cy^2$, que Gauss note $\f{a}{b}{c}$ : de même que le produit
de deux nombres de la forme $x^2 + ny^2$ est encore de cette forme, deux
formes de même déterminant $b^2 - ac$ en donnent une troisième, leur
composée. Gauss donne $\f{8}{-1}{37}$ pour la forme composée de
$\f{16}{3}{19}$ et de $\f{8}{1}{37}$, Germain répond que «~ce produit est aussi $\f{13}{-2}{23}$~»,
que le produit de deux formes en donne «~toujours deux~», et qu'il y aurait
dès lors «~plusieurs choses à rectifier~» dans la théorie de Gauss.
L'exemple est à l'article~243, p.~372 de l'édition latine de 1801, à
laquelle renvoie la «~pag.~372~» du feuillet (p.~266 dans la traduction de
1807). Le calcul donne raison
à Gauss. La seconde forme s'explique pourtant : c'est la composée de la forme
opposée $\f{16}{-3}{19}$ avec $\f{8}{1}{37}$, c'est-à-dire une forme
composée «~indirectement~» de la première au sens de l'article~235. Les deux résultats diffèrent de la classe ambiguë
$\f{5}{0}{59}$ dans un groupe de classes cyclique d'ordre~$8$. Lue comme un
énoncé sur les classes où chaque forme est confondue avec son opposée, la
phrase générale de Germain est exacte. Sa conclusion ne l'est pas, car Gauss
avait lui-même fixé le sens de la composition. Aucune étude consultée ne
mentionne ce feuillet. Les calculs sont vérifiés en Lean~4.
\end{abstract}

Les manuscrits de théorie des nombres de Sophie Germain ont été étudiés
surtout pour ses travaux sur le dernier théorème de Fermat
\cite{delcentina2008,laubenbacher-pengelley}, et sa correspondance avec Gauss
a été éditée et commentée par Del~Centina et Fiocca \cite{delcentina-fiocca}.
On sait par ces lettres qu'elle a lu de près la section~V des
\emph{Disquisitiones} : dans les annexes de ses deuxième et troisième lettres,
elle tente de démontrer une affirmation que Gauss avait laissée sans preuve
(art.~267), selon laquelle une forme ternaire de déterminant nul se ramène à
une forme binaire, puis étend le raisonnement aux formes quaternaires et
quinaires \cite[p.~618--622]{delcentina-fiocca}.

Le volume Français 9118 de la Bibliothèque nationale de France, qui réunit sa
correspondance avec les savants de son temps, garde aussi quelques feuillets
détachés de sa main, sans date. L'un d'eux, le feuillet~86, est une note de
lecture sur la composition des formes quadratiques binaires, que Gauss
traite à partir de l'article~234. Dans les sources consultées,
c'est le seul endroit où Germain discute ce chapitre de Gauss pour le
contester.

\section{Le feuillet}\label{sec:feuillet}

Français 9118 porte le titre de «~Correspondance de Sophie Germain avec les
mathématiciens et savants Cauchy, Delambre, Fourier, Gauss, Le Gendre,
d'Ansse de Villoison, etc.~» ; il est numérisé dans Gallica \cite{fr9118}. Il
contient en particulier les brouillons de deux lettres à Gauss signées
«~Le Blanc~», qui correspondent aux lettres envoyées le 21~novembre 1804 et
le 16~novembre 1805 \cite{delcentina-fiocca}. Le feuillet~86 (vue~92 de
Gallica) n'appartient pas à ces brouillons : il fait partie d'une suite de
billets de sa main (ff.~84 à~93), sans date ni destinataire, où voisinent un
problème de centre de gravité, deux notes de lecture d'arithmétique renvoyant
aux p.~217 et~220 d'un ouvrage qu'elles ne nomment pas, et des remarques de
physique.

Le feuillet ne porte que quatre phrases. Les voici transcrites, avec
leur apparat.

\begin{center}
\fbox{\begin{minipage}{0.9\textwidth}\small
\medskip
\centerline{\textsc{Français 9118, f.~86 (vue 92)}}
\medskip
Gauss pag.~372\,\textsuperscript{a} dit que le produit des deux formes
$\f{16}{3}{19}$ $\f{8}{1}{37}$ est $\f{8}{-1}{37}$\,\textsuperscript{b}

\smallskip
Ce produit est aussi $\f{13}{-2}{23}$ Comme on peut
s'en assurer

\smallskip
En général il y a toujours deux formes qui résultent du produit de deux
formes données, mais dans les cas particuliers les deux formes se réduisent
quelquefois à une.

\smallskip
Il semble que l'auteur n'a pas fait cette remarque, et alors il y auroit
plusieurs choses à rectifier dans la théorie qu'il donne du produit de
plusieurs formes quadratiques binaires

\medskip
\hrule
\medskip
\footnotesize
\textsuperscript{a}\,Lu \emph{372} sur l'image ; une première
transcription donnait \emph{272}. C'est la page de l'exemple dans
l'édition latine ; la traduction française le donne p.~266
(section~\ref{sec:gauss}).

\textsuperscript{b}\,Les douze nombres des quatre formes ont été relus
sur l'image. Les quatre formes ont d'ailleurs le même déterminant $-295$
(section~\ref{sec:calcul}).
\medskip
\end{minipage}}
\end{center}

\IfFileExists{fr-9118-f86.png}{%
\begin{figure}[ht]
\centering
\includegraphics[width=0.42\textwidth]{fr-9118-f86.png}
\caption{BnF, Français 9118, f.~86 (vue~92). Source : gallica.bnf.fr /
Bibliothèque nationale de France,
\url{https://gallica.bnf.fr/ark:/12148/btv1b9007572p/f92.item}.
Reproduction exclue de la licence de l'article.}
\label{fig:f86}
\end{figure}}{}

La notation est celle de Gauss : pour des entiers relatifs $a$, $b$, $c$,
$\f{a}{b}{c}$ désigne la forme $ax^2 + 2bxy + cy^2$, à coefficient médian pair, et son
\emph{déterminant} est $b^2 - ac$ ; le discriminant d'aujourd'hui en est le
quadruple. La forme \emph{représente} un entier $m$ s'il existe des
entiers $x$, $y$ avec $ax^2 + 2bxy + cy^2 = m$. Tout tient à ce que $x$ et
$y$ soient entiers : $x^2 + y^2$ représente $5 = 1^2 + 2^2$, mais ni $3$ ni
$7$. La forme est \emph{primitive} si $a$, $b$, $c$ sont premiers entre eux dans leur ensemble,
et \emph{proprement primitive} si $a$, $2b$, $c$ le sont aussi (art.~226), ce qui est le cas de toutes les formes rencontrées ici. Gauss
ramène l'étude des nombres représentés au classement des formes d'un même
déterminant \cite[p.~603]{delcentina-fiocca}.

Le «~produit~» de deux formes est ce que Gauss appelle leur
\emph{composition}. Son modèle est une identité ancienne,
rappelée par Del~Centina et Fiocca à propos d'une autre lettre de Germain
\cite[p.~622]{delcentina-fiocca} :
\[
(x^2 + ny^2)(z^2 + nw^2) = (xz - nyw)^2 + n\,(xw + yz)^2 .
\]
Le produit de deux nombres de la forme $x^2 + ny^2$ est encore de cette
forme, et les nouvelles variables sont bilinéaires en $x, y$ et $z, w$.
Euler s'en sert encore en 1777, au début d'un mémoire où il cherche les puissances
d'un nombre $a^2 + nb^2$ qui sont de la forme $x^2 + ny^2$ avec $y$ aussi
petit que possible \cite[§§~1--5, p.~3--6]{e683}.
Gauss appelle \emph{composée} de $f$ et de $f'$ toute forme $F$ telle que
$F(X,Y) = f(x,y)\,f'(x',y')$ lorsque $X$ et $Y$ sont certaines
combinaisons bilinéaires de $x,y$ et de $x',y'$ (art.~235). L'identité
contient déjà l'ambiguïté que relève le feuillet : changer $w$ en $-w$
donne une seconde écriture, $(xz + nyw)^2 + n\,(xw - yz)^2$, et revient à
remplacer la seconde forme par son \emph{opposée}, obtenue en changeant le
signe du coefficient médian. Ici la forme $x^2 + ny^2$ est sa propre
opposée et le résultat ne change pas ; pour d'autres formes, les deux
écritures conduisent à deux composées différentes. C'est ce
qu'observe le feuillet (section~\ref{sec:objection}).

Le feuillet ne contient aucun calcul. Sa dernière phrase désigne Gauss
comme «~l'auteur~», tournure de note de lecture plutôt que de lettre.

\section{Le passage de Gauss}\label{sec:gauss}

L'exemple se trouve à l'article~243 des \emph{Disquisitiones}, dans les
applications que Gauss donne de la composition après en avoir établi la
théorie générale (art.~234--242). Le problème y est restreint par trois
conditions posées à l'article~242 : les deux formes ont le même
déterminant, les nombres $m$, $m'$ attachés à chacune sont premiers entre eux, et,
troisièmement, «~forma quaesita directe ex vtraque $f$, $f'$ composita
sit~» \cite[p.~365]{gauss1801} ; la traduction rend : «~que la forme cherchée soit composée
directement des formes $f$, $f'$~» \cite[p.~261]{gauss1807}. L'article~243 traite ensuite le cas où
les premiers coefficients sont des puissances d'un même nombre premier, et
l'illustre ainsi \cite[p.~372]{gauss1801} :

\begin{quote}
Si e.~g. quaeritur forma composita ex $(16, 3, 19)$ et $(8, 1, 37)$, est
$h = 2$, $\varkappa = 4$, $\lambda = 3$, $\nu = 2$. [\dots] adeoque
faciendo $k = 9$, $B = -1$ atque $C = 37$, siue $(8, -1, 37)$ forma
quaesita.
\end{quote}

\noindent La traduction de Poullet-Delisle conclut de même, p.~266 :
«~donc $(8, -1, 37)$ est la forme cherchée~» \cite[p.~266]{gauss1807}. Le
résultat cité par Germain est bien celui de Gauss, signe du
coefficient médian compris.

Reste le numéro de page. La «~pag.~372~» du feuillet est celle de
l'exemple dans l'édition latine (Leipzig, 1801) ; dans la traduction
française (Paris, 1807), il est p.~266. Les deux éditions ont été consultées sur les numérisations
d'Internet Archive \cite{gauss1801,gauss1807}. Germain lisait donc
l'exemple dans le texte latin, ce qui s'accorde avec ses lettres de 1804 et
1805, qui renvoient aux articles des \emph{Disquisitiones}, qu'elle ne
pouvait lire alors qu'en latin \cite{delcentina-fiocca}. La page ne date
pas pour autant la note : l'édition latine restait à sa disposition après
1807.

\section{Le calcul}\label{sec:calcul}

\subsection{Un même déterminant, huit classes}

Les quatre formes du feuillet ont le même déterminant :
\[
3^2 - 16\cdot 19 \;=\; 1^2 - 8\cdot 37 \;=\; (-1)^2 - 8\cdot 37
\;=\; (-2)^2 - 13\cdot 23 \;=\; -295.
\]

Deux formes sont \emph{équivalentes} si l'une se change en l'autre par une
substitution $x = \alpha x' + \beta y'$, $y = \gamma x' + \delta y'$ à
coefficients entiers et de déterminant $\alpha\delta - \beta\gamma = \pm 1$ ;
Gauss dit l'équivalence \emph{propre} si ce déterminant vaut $+1$,
\emph{impropre} s'il vaut $-1$ (art.~157). Une forme $\f{a}{b}{c}$ et son
\emph{opposée} $\f{a}{-b}{c}$ (art.~159) sont toujours improprement
équivalentes, par $y \mapsto -y$ ; elles ne sont en général pas proprement
équivalentes. Pour un déterminant négatif, toute forme est proprement
équivalente à une forme \emph{réduite}, avec $|2b| \leq a \leq c$
(art.~171), et deux formes réduites distinctes ne sont pas proprement
équivalentes, hors de deux cas limites qui ne se présentent pas ici
(art.~172).

\begin{proposition}\label{prop:reduites}
Les formes réduites proprement primitives de déterminant $-295$ sont les
huit formes
\[
\f{1}{0}{295},\quad \f{5}{0}{59},\quad \f{8}{\pm 1}{37},\quad
\f{13}{\pm 2}{23},\quad \f{16}{\pm 3}{19}.
\]
Il y a donc huit classes pour l'équivalence propre. Les formes
$\f{8}{-1}{37}$ et $\f{13}{-2}{23}$ ne sont équivalentes ni proprement ni
improprement.
\end{proposition}

\begin{proof}
Si $|2b| \leq a \leq c$, alors $3a^2 \leq 4ac - 4b^2 = 4\cdot 295$, d'où
$a \leq 19$ ; il suffit d'essayer les $a \leq 19$ et les $b$ avec $|2b| \leq a$ tels
que $a$ divise $b^2 + 295$. On trouve seize formes réduites primitives ;
les huit autres, comme $\f{2}{1}{148}$, ont $a$ et $c$ pairs et sont
improprement primitives. Pour la seconde assertion, $\f{8}{-1}{37}$
représente $8$, et $\f{13}{-2}{23}$ ne le représente pas : de
$13x^2 - 4xy + 23y^2 = 8$ il vient $(13x - 2y)^2 + 295\,y^2 = 104$, donc
$y = 0$ et $13x^2 = 8$, impossible. Or deux formes équivalentes
représentent les mêmes nombres.
\end{proof}

\subsection{Composer à la manière de Dirichlet}

La méthode de Gauss (art.~236--243) est longue. Dirichlet l'a ramenée en 1851
à une identité \cite{dirichlet} ; Dickson en donne le principe
\cite[p.~65--66]{dickson}, et Cox l'expose dans un langage moderne
\cite[§3]{cox}. Deux formes de même déterminant $D$ sont dites
\emph{unies} si elles s'écrivent
\[
f_1 = \f{a_1}{B}{a_2 C}, \qquad f_2 = \f{a_2}{B}{a_1 C},
\qquad B^2 - a_1 a_2 C = D,
\]
avec $a_1$ et $a_2$ premiers entre eux. Un développement direct donne alors
\begin{equation}\label{eq:dirichlet}
f_1(x,y)\,f_2(z,w) = a_1 a_2\,X^2 + 2B\,XY + C\,Y^2,
\qquad
\begin{aligned}
X &= xz - C\,yw,\\
Y &= a_1\,xw + a_2\,yz + 2B\,yw,
\end{aligned}
\end{equation}
de sorte que $F = \f{a_1 a_2}{B}{C}$ est composée de $f_1$ et de $f_2$.
Composer deux formes données revient donc à les remplacer par des formes
proprement équivalentes et unies : il faut des premiers coefficients
$a_1$, $a_2$ premiers entre eux, représentés par les deux formes, et un même
coefficient médian $B$, avec $B^2 \equiv D$ modulo $a_1 a_2$.

\subsection{Le produit de Gauss et celui de Germain}

La forme $\f{16}{3}{19}$ représente $19$ (pour $x = 0$, $y = 1$) et
$\f{8}{1}{37}$ représente $8$, d'où le choix $a_1 = 19$, $a_2 = 8$. Le
coefficient $B$ doit satisfaire $B^2 \equiv -295$ modulo $152 = 19 \cdot 8$.
Modulo~$19$, les racines de $-295$ sont $\pm 3$. La forme $\f{16}{3}{19}$,
écrite avec $19$ en tête, est $\f{19}{-3}{16}$ : elle impose $B \equiv -3$
(mod.~19). Son opposée $\f{16}{-3}{19}$ imposerait $B \equiv 3$. Modulo~$8$,
la forme $\f{8}{1}{37}$ impose $B \equiv 1$. Les deux systèmes donnent
\begin{align*}
B &\equiv -3 \pmod{19}, & B &\equiv 1 \pmod 8 & &\Longrightarrow & B &= 73 ;\\
B &\equiv 3 \pmod{19}, & B &\equiv 1 \pmod 8 & &\Longrightarrow & B &= 41 .
\end{align*}
Le reste est mécanique (tableau~\ref{tab:compo}). Pour $B = 73$, la
substitution propre $x = -y'$, $y = x' + 4y'$ change $\f{16}{3}{19}$ en
$\f{19}{73}{296}$, et $x = x' + 9y'$, $y = y'$ change $\f{8}{1}{37}$ en
$\f{8}{73}{703}$ ; ces deux formes sont unies, avec $C = 37$, et
\eqref{eq:dirichlet} donne la composée $\f{152}{73}{37}$. La substitution
propre $x = -x'$, $y = 2x' - y'$ la réduit à $\f{8}{-1}{37}$ : c'est le
résultat de Gauss. Pour $B = 41$, le calcul part de l'opposée $\f{16}{-3}{19}$,
changée en $\f{19}{41}{104}$ par $x = -y'$, $y = x' + 2y'$ ; $\f{8}{1}{37}$
devient $\f{8}{41}{247}$ par $x = x' + 5y'$, $y = y'$ ; la composée
$\f{152}{41}{13}$ se réduit à $\f{13}{-2}{23}$ par $x = -y'$,
$y = x' + 3y'$. C'est la forme de Germain.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{l>{$}c<{$}>{$}c<{$}>{$}c<{$}>{$}c<{$}>{$}c<{$}>{$}c<{$}}
 & f_1 & \text{unie} & \text{unie à } f_2 & B & \text{composée} & \text{réduite}\\
\hline
Gauss & \f{16}{3}{19} & \f{19}{73}{296} & \f{8}{73}{703}
  & 73 & \f{152}{73}{37} & \f{8}{-1}{37}\\
Germain & \f{16}{-3}{19} & \f{19}{41}{104} & \f{8}{41}{247}
  & 41 & \f{152}{41}{13} & \f{13}{-2}{23}
\end{tabular}
\caption{Les deux compositions par la méthode de Dirichlet, avec
$f_2 = \f{8}{1}{37}$ ; les formes unies sont proprement équivalentes aux
facteurs. Les deux lignes ne diffèrent que par le signe de la
racine de $-295$ modulo~$19$, c'est-à-dire par le choix entre
$\f{16}{3}{19}$ et son opposée.}
\label{tab:compo}
\end{table}

\begin{proposition}\label{prop:compo}
Pour l'équivalence propre,
\[
\f{16}{3}{19} \circ \f{8}{1}{37} = \f{8}{-1}{37},
\qquad
\f{16}{-3}{19} \circ \f{8}{1}{37} = \f{13}{-2}{23},
\]
et les deux résultats diffèrent de la classe ambiguë $\f{5}{0}{59}$,
d'ordre~$2$ :
\[
\f{8}{-1}{37} \circ \f{5}{0}{59} = \f{13}{-2}{23},
\qquad
\f{5}{0}{59} \circ \f{5}{0}{59} = \f{1}{0}{295}.
\]
\end{proposition}

\begin{proof}
Les deux premières égalités sont le tableau~\ref{tab:compo}. Pour la
troisième, $\f{8}{-1}{37}$ devient $\f{8}{15}{65}$ par $x = x' + 2y'$,
$y = y'$, et $\f{5}{0}{59}$ devient $\f{5}{15}{104}$ par $x = x' + 3y'$,
$y = y'$ ; elles sont unies avec $a_1 = 8$, $a_2 = 5$, $B = 15$, $C = 13$,
et la composée $\f{40}{15}{13}$ se réduit à $\f{13}{-2}{23}$. Pour la
quatrième, $\f{5}{0}{59}$ et $\f{59}{0}{5}$, proprement équivalentes, sont
unies avec $a_1 = 5$, $a_2 = 59$, $B = 0$, $C = 1$, et leur composée est
$\f{295}{0}{1} \sim \f{1}{0}{295}$, la forme principale.
\end{proof}

Le groupe des huit classes est cyclique, engendré par $g = \f{8}{1}{37}$ :
ses puissances successives sont
\[
\begin{gathered}
g = \f{8}{1}{37},\quad g^2 = \f{16}{-3}{19},\quad g^3 = \f{13}{-2}{23},\quad
g^4 = \f{5}{0}{59},\\
g^5 = \f{13}{2}{23},\quad g^6 = \f{16}{3}{19},\quad g^7 = \f{8}{-1}{37},
\end{gathered}
\]
et $g^8 = \f{1}{0}{295}$. Dans ce tableau, l'exemple de Gauss se lit
$g^6 \cdot g = g^7$, et la forme de Germain $g^{-6} \cdot g = g^2 \cdot g = g^3$ ; elles
diffèrent de $g^4$, la seule classe ambiguë autre que la principale. Les
classes $g^k$ et $g^{-k}$ sont formées de formes opposées. Chaque ligne du
tableau, $g^k \circ g = g^{k+1}$, est démontrée en Lean par la même
méthode ; la structure de groupe elle-même ne l'est pas.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  cls/.style={circle,draw,minimum size=8mm,inner sep=0pt},
  fac/.style={cls,very thick},
  gauss/.style={cls,very thick,fill=black!15},
  germain/.style={cls,very thick,dashed,fill=black!5},
  >={Stealth}]
\node[cls] (n0) at (90:2.3) {$1$};
\node[font=\scriptsize] at (90:3.35) {$(1,0,295)$};
\node[fac] (n1) at (45:2.3) {$g^{1}$};
\node[font=\scriptsize] at (45:3.35) {$(8,1,37)$};
\node[cls] (n2) at (0:2.3) {$g^{2}$};
\node[font=\scriptsize] at (0:3.35) {$(16,-3,19)$};
\node[germain] (n3) at (-45:2.3) {$g^{3}$};
\node[font=\scriptsize] at (-45:3.35) {$(13,-2,23)$};
\node[cls] (n4) at (-90:2.3) {$g^{4}$};
\node[font=\scriptsize] at (-90:3.35) {$(5,0,59)$};
\node[cls] (n5) at (-135:2.3) {$g^{5}$};
\node[font=\scriptsize] at (-135:3.35) {$(13,2,23)$};
\node[fac] (n6) at (-180:2.3) {$g^{6}$};
\node[font=\scriptsize] at (-180:3.35) {$(16,3,19)$};
\node[gauss] (n7) at (-225:2.3) {$g^{7}$};
\node[font=\scriptsize] at (-225:3.35) {$(8,-1,37)$};
\foreach \k [evaluate=\k as \j using {int(mod(\k+1,8))}] in {0,...,7}
  \draw[->,black!45] (n\k) -- (n\j);
\foreach \k/\j in {1/7,2/6,3/5}
  \draw[dotted] (n\k) -- (n\j);
\draw[->,thick] (n6) to[bend left=25] node[pos=0.5,left=4pt,font=\small]{Gauss} (n7);
\draw[->,thick,dashed] (n2) to[bend left=25] node[pos=0.5,right=4pt,font=\small]{Germain} (n3);
\end{tikzpicture}
\caption{Les huit classes de déterminant $-295$, puissances de
$g = \f{8}{1}{37}$ ; les flèches grises sont la multiplication par $g$.
Les facteurs de l'article~243 sont $g^6 = \f{16}{3}{19}$ et $g$ (traits
épais). Gauss obtient $g^6 \cdot g = g^7 = \f{8}{-1}{37}$ (fond gris) ;
la forme de Germain, $\f{13}{-2}{23} = g^3$ (tirets), est
$g^{-6}\cdot g = g^2 \cdot g$, la composée où le premier facteur est
remplacé par son opposé. Les classes opposées $g^k$ et $g^{-k}$ sont
symétriques par rapport à l'axe vertical (pointillés).}
\label{fig:cycle}
\end{figure}

\section{Directement ou indirectement}\label{sec:objection}

Le calcul de Germain n'est pas faux : $\f{13}{-2}{23}$ est bien composée de
$\f{16}{3}{19}$ et de $\f{8}{1}{37}$, en un sens que Gauss définit lui-même.
À l'article~235, il distingue, dans la transformation de $F$ en $ff'$, les
cas où chacune des deux formes est prise \emph{directement} ou
\emph{indirectement}, selon le signe d'un nombre $n$ attaché à la
transformation ; une forme composée peut l'être «~directement des deux
formes~», «~indirectement de ces deux mêmes formes~», ou directement de
l'une et indirectement de l'autre \cite[p.~248]{gauss1807}. Remplacer $f$
par son opposée change le signe de $n$. Comme $\f{13}{-2}{23}$ est composée
directement de $\f{16}{-3}{19}$ et de $\f{8}{1}{37}$, elle est composée de
$\f{16}{3}{19}$ indirectement et de $\f{8}{1}{37}$ directement. Gauss tire
lui-même cette conséquence à l'article~249 : si $F$ est composée directement
de $f$ et $g$, elle est aussi composée des opposées $f'$ et $g'$, «~mais
indirectement de chacune d'elles~» \cite[p.~274]{gauss1807}.

Gauss a aussi décidé lequel de ces sens porterait le nom de composition. À la
fin de l'article~239, il convient que, «~lorsque nous parlerons d'une forme
composée de deux autres, on devra toujours entendre que chaque forme entre
directement dans la composition~» \cite[p.~256]{gauss1807} ; et la
troisième condition de l'article~242, rappelée plus haut, l'exige
expressément du problème que l'exemple illustre. Avec cette convention, la
forme composée est déterminée à équivalence propre près (art.~239), et la
classe composée ne dépend que des classes des facteurs (art.~249) : c'est
ce qui fait des classes de déterminant $-295$ le groupe d'ordre~$8$ décrit
plus haut. Dans ce cadre, $\f{8}{-1}{37}$ est la seule réponse, et rien
n'est à rectifier.

La phrase générale du feuillet n'est pas pour autant à écarter. Dès qu'une
forme n'est plus distinguée de son opposée, c'est-à-dire dès que le
raisonnement porte sur les classes pour l'équivalence au sens large, propre
ou impropre, le produit cesse d'être unique, et le nombre de ses valeurs est
celui qu'annonce Germain.

\begin{proposition}\label{prop:deux}
Soient $K$ et $L$ deux classes proprement primitives de même déterminant, et
$\bar K$, $\bar L$ leurs opposées. Les classes composées d'un élément de
$\{K, \bar K\}$ et d'un élément de $\{L, \bar L\}$ forment au plus deux
paires de classes opposées, $\{KL, \bar K \bar L\}$ et
$\{K \bar L, \bar K L\}$. Ces deux paires sont égales si et seulement si
$K$ ou $L$ est une classe ambiguë, c'est-à-dire d'ordre $1$ ou $2$ dans le
groupe des classes.
\end{proposition}

\begin{proof}
La classe opposée $\bar K$ est l'inverse de $K$ dans le groupe des classes,
puisque deux classes opposées composées donnent la classe principale ; et
$\bar K \bar L$ est l'opposée de $KL$ (art.~249 ; voir aussi \cite[p.~64]{dickson}). Les deux paires sont
égales si $KL = K\bar L$, c'est-à-dire $L = \bar L$, ou si $KL = \bar K L$,
c'est-à-dire $K = \bar K$ ; une classe égale à son opposée est une classe
ambiguë.
\end{proof}

C'est, presque mot pour mot, la troisième phrase du feuillet : «~il y a
toujours deux formes qui résultent du produit de deux formes données, mais
dans les cas particuliers les deux formes se réduisent quelquefois à
une~». Dans l'exemple, $K = \f{16}{3}{19}$ et $L = \f{8}{1}{37}$ ne sont pas
ambiguës, et les deux paires sont $\f{8}{\pm 1}{37}$ et
$\f{13}{\pm 2}{23}$. Le feuillet ne formule pas
cette proposition, qui est une lecture du présent article ; elle n'ajoute à
la phrase que la condition des cas particuliers, que Germain laisse dans le
vague.

Germain voit que le produit de deux
formes n'est déterminé qu'une fois choisie l'orientation de chacune, ce qui
est vrai et qui n'a rien d'évident ; Gauss lui-même dit de la distinction
entre composition directe et indirecte qu'elle «~paraît stérile au premier
abord~» \cite[p.~248]{gauss1807}. Elle en conclut que Gauss ne l'a pas vu,
alors qu'il a fait de cette distinction, à l'article~235, et de
l'équivalence propre, depuis l'article~157, le fondement de sa théorie. Il
se peut qu'elle ait lu l'exemple de l'article~243 sans les définitions
des articles~235 et~239, ou sans en mesurer la portée. On peut aussi lire
la note autrement. Germain ne relève aucune erreur de calcul et ne rejette
pas la forme de Gauss ; ce qu'elle refuse, c'est qu'il n'y en ait qu'une, et
sa cible serait alors l'unicité de la composée plutôt que l'exemple. Rien,
sur le feuillet, ne permet de choisir entre ces deux lectures.

\section{Lecture moderne}\label{sec:moderne}

Une forme s'écrit aujourd'hui $ax^2 + Bxy + cy^2$, sans condition sur
$B$, et son \emph{discriminant} est $\Delta = B^2 - 4ac$. Pour une forme
$\f{a}{b}{c}$ de Gauss, $B = 2b$ et $\Delta = 4(b^2 - ac)$ ; les formes
proprement primitives de Gauss sont les formes primitives au sens moderne,
avec $\operatorname{pgcd}(a, B, c) = 1$. Le déterminant $-295$ devient le
discriminant $-1180$.

Le groupe $\mathrm{SL}_2(\mathbf{Z})$ agit sur les formes par changement de
variables, et deux formes sont proprement équivalentes au sens de Gauss si
elles sont dans la même orbite. Pour $\Delta < 0$, l'ensemble $C(\Delta)$ des
orbites de formes primitives définies positives est un groupe fini pour la
composition, isomorphe au groupe des classes d'idéaux propres de l'ordre
$\mathcal{O}$ de discriminant $\Delta$ \cite[th.~7.7]{cox}. Cette
correspondance, qui remonte à Dedekind, associe une forme à un idéal muni
d'une base, et il faut orienter cette base : c'est là que se retrouve la
distinction entre composition directe et indirecte. L'opposée d'une forme
correspond à l'idéal conjugué, dont le produit avec l'idéal de départ est
principal ; la classe opposée est donc l'inverse. Pour $\Delta = -1180$,
$\mathcal{O} = \mathbf{Z}[\sqrt{-295}]$, l'ordre de conducteur~$2$ du corps
$\mathbf{Q}(\sqrt{-295})$, et $C(-1180)$ est le groupe cyclique d'ordre~$8$
de la section~\ref{sec:calcul}.

Le théorème d'unicité de Gauss s'énonce alors ainsi.

\begin{theoreme}[Gauss, art.~235--240]
Soient $f$ et $g$ deux formes primitives définies positives de même
discriminant $\Delta$, de premiers coefficients $a = f(1,0)$ et
$a' = g(1,0)$. Il existe une forme $F$ et deux formes bilinéaires à
coefficients entiers
\[
X = p_1xz + q_1xw + r_1yz + s_1yw, \qquad Y = p_2xz + q_2xw + r_2yz + s_2yw
\]
telles que
\[
f(x,y)\,g(z,w) = F(X,Y), \qquad p_1q_2 - p_2q_1 = a, \qquad
p_1r_2 - p_2r_1 = a'. \tag{$\ast$}
\]
Toute forme $F$ qui vérifie $(\ast)$ est primitive de discriminant $\Delta$,
et sa classe sous $\mathrm{SL}_2(\mathbf{Z})$ ne dépend que des classes de
$f$ et de $g$ : c'est leur produit dans $C(\Delta)$.
\end{theoreme}

Les deux dernières égalités de $(\ast)$ sont la composition directe de
Gauss. En faisant $y = 0$, puis $w = 0$, dans l'identité
$f(x,y)\,g(z,w) = F(X,Y)$, on voit que les deux déterminants valent de toute
façon $\pm a$ et $\pm a'$ ; l'hypothèse porte seulement sur leurs signes.
Qu'on l'abandonne, et l'unicité tombe. Le feuillet en donne le
contre-exemple. Avec $f = \f{16}{3}{19}$ et $g = \f{8}{1}{37}$, en notation
de Gauss, on a $f(x,y)\,g(z,w) = \f{8}{-1}{37}(X,Y)$ pour
\[
X = -4xz - xw - yz + 9yw, \qquad Y = -4xw - 2yz - yw,
\]
où les deux déterminants valent $16$ et $8$, et aussi
$f(x,y)\,g(z,w) = \f{13}{-2}{23}(X',Y')$ pour
\[
X' = -2xz + 5xw - 3yz - 4yw, \qquad Y' = -2xz - 3xw + yz - 5yw,
\]
où ils valent $16$ et $-8$. Le signe de $8 = g(1,0)$ s'est inversé : la
seconde composition est indirecte. Les formes $\f{8}{-1}{37}$ et
$\f{13}{-2}{23}$ n'étant équivalentes ni proprement ni improprement
(proposition~\ref{prop:reduites}), le produit cesse alors d'être défini,
même à équivalence au sens large près.

Le feuillet raisonne, sans le dire, avec $\mathrm{GL}_2(\mathbf{Z})$, qui
admet aussi l'équivalence impropre. Les orbites sont alors les paires
$\{K, K^{-1}\}$, c'est-à-dire le quotient de $C(\Delta)$ par l'involution
$K \mapsto K^{-1}$. Ce quotient n'hérite d'aucune loi de groupe : le produit
de deux paires est en général formé des deux paires de la
proposition~\ref{prop:deux}, et il se réduit à une seule lorsque l'un des
facteurs est d'ordre $1$ ou $2$, c'est-à-dire ambigu. La convention de
l'article~239 revient à travailler dans $C(\Delta)$ plutôt que dans ce
quotient.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>={Stealth},scale=0.85]
\fill[black!6] (-1.1,1.905) arc (120:60:2.2) -- (1.1,8.4) -- (-1.1,8.4) -- cycle;
\draw[->] (-3.4,0) -- (3.4,0) node[right,font=\scriptsize]{$\operatorname{Re}\tau$};
\draw[->] (0,0) -- (0,8.700000000000001) node[above,font=\scriptsize]{$\operatorname{Im}\tau$};
\draw (-1.1,0) -- (-1.1,8.4) (1.1,0) -- (1.1,8.4);
\draw (2.2,0) arc (0:180:2.2);
\node[below,font=\scriptsize] at (-1.1,0) {$-\tfrac12$};
\node[below,font=\scriptsize] at (1.1,0) {$\tfrac12$};
\node[below,font=\scriptsize] at (2.2,0) {$1$};
\node[below,font=\scriptsize] at (-2.2,0) {$-1$};
\fill (0.000,7.557) circle (1.4pt);
\draw[black!40] (0.000,7.557) -- (1.7,7.557) node[right,black,font=\scriptsize,inner sep=2pt] {$(5,0,59)$};
\fill (-0.275,4.723) circle (1.4pt);
\draw[black!40] (-0.275,4.723) -- (-1.7,4.723) node[left,black,font=\scriptsize,inner sep=2pt] {$(8,2,37)$};
\fill (0.275,4.723) circle (1.4pt);
\draw[black!40] (0.275,4.723) -- (1.7,4.723) node[right,black,font=\scriptsize,inner sep=2pt] {$(8,-2,37)$};
\fill (-0.338,2.907) circle (1.4pt);
\draw[black!40] (-0.338,2.907) -- (-1.7,2.907) node[left,black,font=\scriptsize,inner sep=2pt] {$(13,4,23)$};
\fill (0.338,2.907) circle (1.4pt);
\draw[black!40] (0.338,2.907) -- (1.7,2.907) node[right,black,font=\scriptsize,inner sep=2pt] {$(13,-4,23)$};
\fill (-0.413,2.362) circle (1.4pt);
\draw[black!40] (-0.413,2.362) -- (-1.7,2.362) node[left,black,font=\scriptsize,inner sep=2pt] {$(16,6,19)$};
\fill (0.413,2.362) circle (1.4pt);
\draw[black!40] (0.413,2.362) -- (1.7,2.362) node[right,black,font=\scriptsize,inner sep=2pt] {$(16,-6,19)$};
\draw[thick,dotted] (-0.275,4.723) -- (0.275,4.723);
\draw[thick,dotted] (-0.338,2.907) -- (0.338,2.907);
\draw[thick,dotted] (-0.413,2.362) -- (0.413,2.362);
\node[left,font=\scriptsize,align=right] at (-0.2,8.4) {$(1,0,295)$, plus haut :\\ $\tau = i\sqrt{295} \approx 17{,}2\,i$};
\end{tikzpicture}
\caption{Les huit formes réduites primitives de discriminant $-1180$,
notées $(a,B,c)$ en notation moderne, placées au point
$\tau = (-B + i\sqrt{|\Delta|})/2a$, racine de $a\tau^2 + B\tau + c$,
dans le domaine fondamental de
$\mathrm{SL}_2(\mathbf{Z})$ (en gris). Une forme et son opposée sont
symétriques par rapport à l'axe imaginaire (reliées en pointillés) : l'équivalence
propre les sépare ; l'équivalence impropre, qui agit par
$\tau \mapsto -\bar\tau$, les identifie.}
\label{fig:demi-plan}
\end{figure}

Il faut, pour que le phénomène apparaisse, une classe d'ordre au moins~$3$.
Le plus petit déterminant négatif qui en possède une est $-11$
(discriminant $-44$) : les formes réduites proprement primitives sont
$\f{1}{0}{11}$ et $\f{3}{\pm 1}{4}$, et le groupe est cyclique d'ordre~$3$.
Composée directement avec elle-même, $\f{3}{1}{4}$ donne $\f{3}{-1}{4}$ ;
composée avec son opposée, elle donne la forme principale $\f{1}{0}{11}$.
C'est l'exemple le plus simple du «~toujours deux~» de Germain ; Gauss en a
choisi un dans un groupe d'ordre~$8$.

On peut aussi prendre le parti du feuillet. Une forme et son opposée
représentent les mêmes entiers, puisque $(x,y) \mapsto (x,-y)$ est une
bijection de $\mathbf{Z}^2$. Pour qui s'intéresse aux nombres représentés,
comme Germain dans ses lettres à Gauss \cite[p.~622]{delcentina-fiocca},
l'objet naturel est donc la paire $\{K, K^{-1}\}$, et le produit à deux
valeurs y prend un sens précis : si $m$ est représenté par une forme de
$\{K, K^{-1}\}$ et $n$ par une forme de $\{L, L^{-1}\}$, alors $mn$ est
représenté par une forme de chacune des deux paires $\{KL, (KL)^{-1}\}$ et
$\{KL^{-1}, K^{-1}L\}$. Il suffit de composer la forme qui représente $m$
avec celle qui représente $n$, puis avec son opposée. La loi se linéarise
dans l'algèbre du groupe $\mathbf{Q}[C(\Delta)]$ : en posant
$\langle K \rangle = K + K^{-1}$,
\[
\langle K \rangle \, \langle L \rangle = \langle KL \rangle + \langle KL^{-1} \rangle ,
\]
et les $\langle K \rangle$ engendrent la sous-algèbre des éléments invariants
par inversion. Le «~toujours deux~» de Germain y devient une somme de deux
termes, et le produit est bien défini. Les paires forment ce que Buchstaber
appelle un groupe à deux valeurs, obtenu par sa construction des classes à
partir d'un groupe abélien et de l'automorphisme $K \mapsto K^{-1}$
\cite[§6]{buchstaber}, \cite[construction~1.3]{bgv} ; Buchstaber et Veselov ont relu dans ce cadre l'approche
des formes binaires par le topographe de Conway \cite{buchstaber-veselov}.
Ce cadre suffit aux questions de représentation. Il ne donne pas de groupe,
et c'est pour en avoir un que Gauss a imposé sa convention.

Bhargava a donné en 2004 une nouvelle lecture de la composition de Gauss, à
partir des cubes $2 \times 2 \times 2$ d'entiers : chaque cube définit trois
formes dont la composée est triviale \cite{bhargava}. Le groupe de classes y
est encore défini à équivalence propre près, par l'action de
$\mathrm{SL}_2(\mathbf{Z})^3$ sur les cubes.

\section*{Questions ouvertes}

La note a-t-elle été envoyée ? Le feuillet a la forme d'une note de
lecture, non d'un brouillon de lettre. Les formes qu'il cite n'apparaissent
pas dans l'édition de la correspondance entre Germain et Gauss par
Del~Centina et Fiocca, où la seule discussion de composition est celle de la
lettre de Gauss du 30~avril 1807, sur une autre proposition
\cite{delcentina-fiocca}. Selon ces auteurs, les lettres de Gauss à Germain
sont conservées dans Français 9118, sauf celle du 30~avril 1807. La
biographie de Bucciarelli et Dworsky cite cette lettre et son
contre-exemple, $15^{11} + 8^{11}$, sans parler de composition
\cite[p.~22 et~25--26]{bucciarelli}. Seule une lecture complète des
lettres de Gauss dirait si l'objection a laissé une trace ailleurs.

Les notes voisines des ff.~85 et~87 renvoient aux p.~217 et~220 d'un
ouvrage qu'elles ne nomment pas. Si c'est encore l'édition latine de Gauss, ces
billets formeraient une même série de lectures ; rien, sur les feuillets,
ne permet de le vérifier.

\section*{Sources et vérification}

Le feuillet a été transcrit sur la numérisation de Gallica
\cite{fr9118}. Les pages de Gauss citées ont été lues sur les
numérisations d'Internet Archive des éditions de 1801 et de 1807
\cite{gauss1801,gauss1807}.

Les calculs sont démontrés en Lean~4 avec mathlib. Les preuves sont dans
le fichier \path{Germain/NumberTheory/Fr9118Composition.lean} du dépôt
\url{https://github.com/Commutator-IO/GermainArchivesProofs}. Les formes y
sont écrites en notation moderne, $\f{a}{2b}{c}$ pour le $\f{a}{b}{c}$ de
Gauss, et une composition est établie en exhibant des formes unies et les
substitutions qui y mènent. Y sont démontrés : l'identité
\eqref{eq:dirichlet} ; les compositions de la proposition~\ref{prop:compo}
et du tableau des puissances de $g$ ; la réduction de Gauss pour les formes
définies positives, et le fait que toute forme proprement primitive de
déterminant $-295$ est proprement équivalente à exactement une des huit
formes de la proposition~\ref{prop:reduites} (\texttt{classes\_295}) ; la
non-équivalence de $\f{8}{-1}{37}$ et $\f{13}{-2}{23}$ ; la
proposition~\ref{prop:deux}, énoncée dans un groupe abélien quelconque ;
enfin l'exemple du déterminant $-11$ de la section~\ref{sec:moderne}. Ne
sont pas formalisés : le fait que la composition soit bien définie sur les
classes, et donc la structure de groupe, ni l'identification de la classe
opposée à l'inverse (art.~249), que la proposition~\ref{prop:deux} prend
pour hypothèse.

La transcription, les recherches bibliographiques, la rédaction de l'article
et les preuves Lean ont été réalisées avec l'aide d'un modèle de langue
(Claude, d'Anthropic), sous la direction de l'auteur. Le texte du
feuillet, numéro de page et douze nombres compris, a été relu en entier par
l'auteur sur l'image de Gallica, et les citations de Gauss sur les
exemplaires numérisés de l'édition latine de 1801 et de la traduction de
1807.

La notice du catalogue BnF Archives et manuscrits décrit le volume dans
son ensemble, comme une correspondance, sans détailler les feuillets
\cite{notice9118}. Les études ci-dessous ont été lues, ou interrogées en
texte intégral sur la cote du volume et sur la composition des formes ;
d'autres ont pu échapper. Aucune ne mentionne le feuillet : ni Dickson, dont le
chapitre sur la composition passe en revue les lecteurs et critiques de
Gauss sans nommer Germain \cite{dickson}, ni Laubenbacher et Pengelley, dont
les sources sont d'autres volumes \cite{laubenbacher-pengelley}, ni Del~Centina
\cite{delcentina2008}, ni Del~Centina et Fiocca \cite{delcentina-fiocca}, ni
Bucciarelli et Dworsky \cite{bucciarelli}, ni l'édition de Stupuy
\cite{stupuy}.
Interrogés par l'auteur, A.~Fiocca et A.~Del~Centina ne se souviennent pas
d'avoir rencontré cette composition (communication personnelle,
10~décembre 2026).

\section*{Remerciements}

L'auteur remercie A.~Fiocca et A.~Del~Centina, qui ont bien voulu répondre à
ses questions sur le feuillet.


{\small\begin{thebibliography}{99}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}

\bibitem{bucciarelli}
L.~L. Bucciarelli et N.~Dworsky, \emph{Sophie Germain: An Essay in the
History of the Theory of Elasticity}, Dordrecht, D.~Reidel, 1980.
\href{https://doi.org/10.1007/978-94-009-9051-7}{doi:10.1007/978-94-009-9051-7}.

\bibitem{bhargava}
M.~Bhargava, «~Higher composition laws I: A new view on Gauss composition,
and quadratic generalizations~», \emph{Annals of Mathematics} 159 (2004),
p.~217--250.
\href{https://doi.org/10.4007/annals.2004.159.217}{doi:10.4007/annals.2004.159.217}.

\bibitem{buchstaber}
V.~M. Buchstaber, «~$n$-valued groups: theory and applications~»,
\emph{Moscow Mathematical Journal} 6 (2006), p.~57--84.
\href{https://doi.org/10.17323/1609-4514-2006-6-1-57-84}{doi:10.17323/1609-4514-2006-6-1-57-84}.

\bibitem{bgv}
V.~M. Buchstaber, A.~A. Gaifullin et A.~P. Veselov, «~Classification of
involutive commutative two-valued groups~», \emph{Russian Mathematical
Surveys} 77 (2022), p.~651--727.
\href{https://doi.org/10.4213/rm10064e}{doi:10.4213/rm10064e} ;
\href{https://arxiv.org/abs/2302.05909}{arXiv:2302.05909}.

\bibitem{buchstaber-veselov}
V.~M. Buchstaber et A.~P. Veselov, «~Conway topograph,
$\mathrm{PGL}_2(\mathbf{Z})$-dynamics and two-valued groups~»,
\emph{Russian Mathematical Surveys} 74 (2019), p.~387--430.
\href{https://doi.org/10.1070/RM9886}{doi:10.1070/RM9886}.

\bibitem{cox}
D.~A. Cox, \emph{Primes of the Form $x^2 + ny^2$: Fermat, Class Field
Theory, and Complex Multiplication}, 2\textsuperscript{e} éd., Hoboken, Wiley, 2013.
\href{https://doi.org/10.1002/9781118400722}{doi:10.1002/9781118400722}.

\bibitem{delcentina2008}
A.~Del~Centina, «~Unpublished manuscripts of Sophie Germain and a
revaluation of her work on Fermat's Last Theorem~», \emph{Archive for
History of Exact Sciences} 62 (2008), p.~349--392.
\href{https://doi.org/10.1007/s00407-007-0016-4}{doi:10.1007/s00407-007-0016-4}.

\bibitem{delcentina-fiocca}
A.~Del~Centina et A.~Fiocca, «~The correspondence between Sophie Germain and
Carl Friedrich Gauss~», \emph{Archive for History of Exact Sciences} 66
(2012), p.~585--700.
\href{https://doi.org/10.1007/s00407-012-0105-x}{doi:10.1007/s00407-012-0105-x}.

\bibitem{dickson}
L.~E. Dickson, \emph{History of the Theory of Numbers}, vol.~III,
\emph{Quadratic and Higher Forms}, Washington, Carnegie Institution of
Washington, 1923, chap.~III, «~Composition of binary quadratic forms~»,
p.~60--79. \url{https://archive.org/details/historyoftheoryo03dickuoft}.

\bibitem{dirichlet}
G.~L. Dirichlet, «~De formarum binariarum secundi gradus compositione~»,
Berlin, 1851 ; repris dans \emph{Journal für die reine und angewandte
Mathematik} 47 (1854), p.~155--160.
\href{https://doi.org/10.1515/crll.1854.47.155}{doi:10.1515/crll.1854.47.155}.

\bibitem{e683} L.~Euler, De singulari genere quaestionum Diophantearum et
methodo maxime recondita eas resolvendi (E683), \emph{Nova Acta Academiae
Scientiarum Imperialis Petropolitanae}~9 (1795), 3--18 ; présenté le
13~janvier 1777. Notice et numérisation : The Euler Archive,
\url{https://scholarlycommons.pacific.edu/euler-works/683/}.

\bibitem{fr9118}
Bibliothèque nationale de France, Français 9118, \emph{Correspondance de
Sophie Germain avec les mathématiciens et savants Cauchy, Delambre, Fourier,
Gauss, Le Gendre, d'Ansse de Villoison, etc.},
\url{https://gallica.bnf.fr/ark:/12148/btv1b9007572p} ; f.~86 :
\url{https://gallica.bnf.fr/ark:/12148/btv1b9007572p/f92.item}.

\bibitem{gauss1801}
C.~F. Gauss, \emph{Disquisitiones arithmeticae}, Leipzig, G.~Fleischer,
1801. Exemplaire numérisé :
\url{https://archive.org/details/disquisitionesa00gaus}.

\bibitem{gauss1807}
C.~F. Gauss, \emph{Recherches arithmétiques}, trad. A.-C.-M. Poullet-Delisle,
Paris, Courcier, 1807. Exemplaire numérisé :
\url{https://archive.org/details/recherchesarithm00gaus}.

\bibitem{laubenbacher-pengelley}
R.~Laubenbacher et D.~Pengelley, «~“Voici ce que j'ai trouvé:” Sophie
Germain's grand plan to prove Fermat's Last Theorem~», \emph{Historia
Mathematica} 37 (2010), p.~641--692.
\href{https://doi.org/10.1016/j.hm.2009.12.002}{doi:10.1016/j.hm.2009.12.002}.

\bibitem{notice9118}
Bibliothèque nationale de France, Archives et manuscrits, notice de
Français~9118, \url{https://archivesetmanuscrits.bnf.fr/ark:/12148/cc542255}
(consultée le 7~décembre 2026).

\bibitem{stupuy}
H.~Stupuy (éd.), \emph{Œuvres philosophiques de Sophie Germain, suivies de
pensées et de lettres inédites}, Paris, Firmin-Didot, 1896.
\url{https://archive.org/details/oeuvresphilosoph00germ}.

\end{thebibliography}}
\end{document}